\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.88in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,xcolor}
\definecolor{crossblue}{RGB}{24,70,146}
\definecolor{citegreen}{RGB}{0,104,74}
\definecolor{urlpurple}{RGB}{117,40,145}
\usepackage[colorlinks,linkcolor=crossblue,citecolor=citegreen,
 urlcolor=urlpurple,breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Linear independence of reciprocal Fibonacci and Lucas sums over pairwise coprime indices}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathcal B}
\newcommand{\R}{\mathcal R}
\newcommand{\W}{\mathcal W}
\newcommand{\ph}{\varphi}
\newcommand{\F}{\Q(\sqrt5)}
\title{Linear independence of reciprocal Fibonacci\\
and Lucas sums over pairwise coprime indices}
\author{twinheterodox\\{\small Prepared with Codex}}
\date{}
\begin{document}
\maketitle
\vspace{-1.5em}

\begin{abstract}
We prove that for every infinite set \(S\) of pairwise coprime positive integers,
the sums of \(1/F_n\) and \(1/L_n\) over \(n\in S\), together with \(1\),
are linearly independent over \(\F\). This removes the hypothesis
\(\sum_{n\in S}1/n<\infty\) of Duverney, Suzuki and Tachiya and in
particular settles the case of all primes. We also prove that two
sums formed by choosing \(1/F_n\) or \(1/L_n\) at each index differ by
a number outside \(\F\) whenever the choices disagree infinitely often.
For real and complex bases \(\alpha\) of Pisot type, we prove a general
criterion for Lambert sums over \(S\). If each index carries a periodic
coefficient sequence from a fixed finite list over \(\Q(\alpha)\), the
sum lies in \(\Q(\alpha)\) exactly when all but finitely many indices
carry the zero sequence.
\end{abstract}

\section{Can the two sums cancel?}

Let \(F_n\) and \(L_n\) be the Fibonacci and Lucas numbers. Both sequences
satisfy \(x_{n+2}=x_{n+1}+x_n\), with initial values
\((F_0,F_1)=(0,1)\) and \((L_0,L_1)=(2,1)\).
Consider the two sums over the primes
\[
 A=\sum_p\frac1{F_p}=1+\frac12+\frac15+\frac1{13}+\cdots,\qquad
 B=\sum_p\frac1{L_p}=\frac13+\frac14+\frac1{11}+\frac1{29}+\cdots .
\]
Could \(A-B\) be rational? Ringer \cite[Corollary~9.18]{ringer} proved that
each sum lies outside \(\F\) and is normal in base
\(\ph=(1+\sqrt5)/2\). Knowing this about each sum separately
does not decide the question. We prove the following joint result.

\begin{theorem}\label{main}
For every infinite set \(S\) of pairwise coprime positive integers,
the three numbers
\[
  1,\qquad \sum_{n\in S}\frac1{F_n},\qquad \sum_{n\in S}\frac1{L_n}
\]
are linearly independent over \(\F\).
\end{theorem}

In particular, \(A-B\) is irrational. In fact \(A-tB\) lies outside
\(\F\) for every \(t\in\F\).

Duverney, Suzuki and Tachiya \cite[Corollary~1.2 and Example~1.3]{dst}
proved Theorem~\ref{main} for odd indices with \(\sum_{n\in S}1/n<\infty\).
Pairwise coprimality allows at most one even index, which adds only a rational term to each sum. Their theorem covers prime squares. For the primes themselves
\(\sum_p1/p\) diverges, and they noted that neither \(A\) nor \(B\) was then known to be irrational.

If \(\sum_{n\in S}1/n\) diverges, the primes in \(S\) already account
for the divergence. Indeed, the composite members \(n\) have distinct
least prime factors \(p(n)\), and \(n\ge p(n)^2\). Hence
\[
 \sum_{\substack{n\in S\\n\ \mathrm{composite}}}\frac1n
 \le \sum_p\frac1{p^2}<\infty .
\]
Ringer \cite[Corollary~9.18, last sentence]{ringer} allows us to add
indices of finite reciprocal sum to the primes in \(S\). Thus the two
earlier results place each sum separately outside \(\F\) for every
\(S\) in Theorem~\ref{main}. In the divergent case we now rule out
cancellation between them.

\subsection{Changing the choice at infinitely many indices}

At each prime \(p\) choose either \(1/F_p\) or \(1/L_p\) and add
the chosen terms. Any finite number of changes alters the sum by a rational
number. We prove the converse, even if some changes increase individual
terms and others decrease them. We allow a finite list of coefficient
pairs so that we can handle all cancellations at once.

\begin{theorem}\label{weights}
Let \(S\) be a set of pairwise coprime positive integers. For each
\(n\in S\) choose \((u_n,v_n)\) from a fixed finite subset of
\(\F^2\). Then
\[
 \sum_{n\in S}\left(\frac{u_n}{F_n}+\frac{v_n}{L_n}\right)\in\F
 \quad\Longleftrightarrow\quad
 (u_n,v_n)=(0,0)\ \text{for all but finitely many }n\in S .
\]
\end{theorem}

For the difference of two choices the three possible pairs are
\((0,0),(1,-1),(-1,1)\). Thus on any such \(S\), infinite disagreement
gives a difference outside \(\F\). Taking a constant pair gives
Theorem~\ref{main}. The finiteness of the list matters. Bounded rational
coefficients alone would allow \((u_n,v_n)=(F_n/L_n,-1)\),
which makes every term zero.

For example, Theorem~\ref{main} gives an irrational difference on the mixed set
\[
 S=\{p:p\equiv1\pmod4\}\ \cup\ \{p^2:p\equiv3\pmod4\},
 \qquad p\ \text{prime}.
\]
The reciprocals of the primes \(1\bmod4\) alone have divergent
sum by Dirichlet's theorem on primes in arithmetic progressions. All the indices are \(1\bmod4\), so the conclusion
does not require both odd residue classes to occur.

There is also a simultaneous conclusion. For any family of infinite
subsets of \(S\) with pairwise finite intersections, take both reciprocal
sums on each subset. All these numbers together with \(1\) are linearly
independent over \(\F\). Indeed, in a finite relation add the pairs of
coefficients at each index. These totals take only finitely many values.
Each participating subset has infinitely many indices in none of the
other participating subsets, so Theorem~\ref{weights} forces its own
pair to vanish.

\subsection{Why use several blocks of coefficients?}

The classical starting point is to expand the reciprocals as geometric
series. The coefficient of \(\ph^{-k}\) then depends on the members of
\(S\) dividing \(k\). Erd\H{o}s \cite[pp.~223--225]{erdos} prescribed
divisor counts at consecutive integers by congruences. Duverney,
Suzuki and Tachiya \cite[\S\S2--3]{dst} distinguished the divisors
by their residues modulo four. In both proofs convergence of
\(\sum_{n\in S}1/n\) helps keep unwanted divisors out of the block.

For the integer-base Lambert sum \(\sum_{n\in S}1/(b^n-1)\),
Erd\H{o}s \cite[p.~226]{erdos} suggested that under pairwise
coprimality Brun's sieve might prove irrationality assuming only
\(\sum_{n\in S,\,n<x}1/n=o(\log\log x)\). He singled out the set of
all primes as a case he could not handle. Tao and Ter\"av\"ainen
later proved irrationality in that case for \(b=2\) \cite[Theorem~1.3]{tt}.

We let the unwanted divisors in and count them. Suppose an index is
coprime to \(3\), and \(3\mid N\). That index divides \(N/3+j\)
exactly when it divides \(N+3j\). Thus the list of divisors for a block
starting at \(N\) also tells us about a shorter block starting at
\(N/3\). We use many such divisions. Each gives us room to prescribe
a new count, while we only have to record the unwanted counts once.
If the sum belonged to the field, two algebraic remainders per block
would suffice to recover all the prescribed counts from that record.
We will show that there are too many possible prescriptions for this
to happen.

\section{Periodic coefficients and reciprocal sums}\label{applications}

The roots of \(x^2-x-1\) are \(\ph\) and \(-\ph^{-1}\).
For odd \(n\), put \(z=\ph^{-n}\). Binet's formulas give
\(\sqrt5 F_n=z^{-1}+z\) and \(L_n=z^{-1}-z\), so
\begin{equation}\label{binet}
 \frac{u}{F_n}+\frac{v}{L_n}
 =\frac{\sqrt5\,u z}{1+z^2}+\frac{v z}{1-z^2}
 =\frac{(v+\sqrt5\,u)z+(v-\sqrt5\,u)z^3}{1-z^4}.
\end{equation}
In the power series the first four coefficients repeat with period four. Even
if the coefficient of \(z\) vanishes, the coefficient of \(z^3\)
survives unless \(u=v=0\). This is the expansion behind
\cite[(1.5) and Corollary~1.2]{dst} and \cite[Appendix~F.12]{ringer}.
It suggests allowing any fixed period. For instance, the numerator
\(z+2z^2\) over \(1-z^3\) gives the repeating coefficients
\(1,2,0,1,2,0,\ldots\).

\begin{theorem}\label{period}
Let \(\alpha\) be an algebraic integer with \(|\alpha|>1\) whose
conjugates other than \(\alpha\) and \(\bar\alpha\) all have modulus
less than one. Put \(K=\Q(\alpha)\). Fix a positive integer \(q\)
and a finite set of polynomials in \(K[z]\) of degree at most \(q\)
with zero constant term. For each member \(n\) of a pairwise coprime
set \(S\) of positive integers choose a polynomial \(P_n\) from this set.
Then
\begin{equation}\label{criterion}
 \sum_{n\in S}\frac{P_n(\alpha^{-n})}{1-\alpha^{-qn}}\in K
 \quad\Longleftrightarrow\quad
 P_n=0\ \text{for all but finitely many }n\in S .
\end{equation}
\end{theorem}

The base condition is that of Duverney, Suzuki and Tachiya
\cite[Theorem~1.1]{dst}. For real \(\alpha>1\) it says that
\(\alpha\) is a Pisot number. Integer bases \(b\ge2\) and the golden
ratio are examples. The series in \eqref{criterion} converges
absolutely, since its terms are \(O(|\alpha|^{-n})\).
For \(\alpha=\ph\) and \(q=4\), use the numerator in \eqref{binet}
and discard the possible even index, whose term is in \(\F\).
This proves Theorem~\ref{weights} from Theorem~\ref{period}.

\subsection{The two Lucas sequences}

We obtain the same result for the full family of recurrences in
\cite[Corollary~1.2]{dst}. Let \(\alpha,K\) be as in
Theorem~\ref{period}, take \(\delta\in\{1,-1\}\) and put
\(\beta=\delta/\alpha\). Define
\[
 U_n=\frac{\alpha^n-\beta^n}{\alpha-\beta},
 \qquad V_n=\alpha^n+\beta^n.
\]
\begin{corollary}\label{lucas}
Theorem~\ref{weights} holds with \(F_n,L_n,\F\) replaced by
\(U_n,V_n,K\), respectively. In particular, for infinite \(S\),
the two reciprocal sums and \(1\) are linearly independent over \(K\).
\end{corollary}
\begin{proof}
The denominators are nonzero since \(|\beta|<1<|\alpha|\).
For odd \(n\), put \(z=\alpha^{-n}\) and \(a=(\alpha-\beta)u\).
Then
\[
 \frac{u}{U_n}+\frac{v}{V_n}
 =\frac{az}{1-\delta z^2}+\frac{vz}{1+\delta z^2}
 =\frac{(a+v)z+\delta(a-v)z^3}{1-z^4}.
\]
The numerator vanishes identically only for \(u=v=0\).
Apply Theorem~\ref{period} and restore any even index.
\end{proof}

\subsection{The four divisor series}

We can also remove the reciprocal summability hypothesis from
the four-series theorem that Duverney, Suzuki and Tachiya used to
obtain the Lucas case. For an infinite pairwise coprime set \(S\) of
odd positive integers write
\[
 a_c(k)=\#\{n\in S:n\mid k,\ n\equiv c\pmod4\}\qquad(c=1,3).
\]
Following \cite[(1.2)--(1.3)]{dst}, for \(j=1,2,3,4\) put
\[
 f_j(z)=\sum_{k\equiv j\ (4)}a_1(k)z^k
        +\sum_{k\equiv j+2\ (4)}a_3(k)z^k ,
\]
where \(k\) runs over positive integers.
\begin{corollary}\label{four}
For \(\alpha,K\) as in Theorem~\ref{period}, the five numbers
\(1,f_1(\alpha^{-1}),f_2(\alpha^{-1}),f_3(\alpha^{-1}),f_4(\alpha^{-1})\)
are linearly independent over \(K\).
\end{corollary}
\begin{proof}
Read the subscripts of \(\lambda_1,\ldots,\lambda_4\in K\) modulo
four. In \(\sum_j\lambda_j f_j\), the divisor \(n\in S\) contributes
to the coefficient at \(k=ni\) the weight
\(\lambda_{ni-(n-1)}\). For \(n\equiv1\pmod4\) this is
\(\lambda_i\), and for \(n\equiv3\pmod4\) it is
\(\lambda_{3i-2}\). In either case, as \(i\) runs from \(1\) to \(4\)
we see all four coefficients in some order. Take these as the
coefficients of \(z,\ldots,z^4\) in \(P_n\). If any \(\lambda_j\)
is nonzero, every \(P_n\) is nonzero, so Theorem~\ref{period}
excludes a value in \(K\).
\end{proof}

\subsection{Lambert sums at powers of one base}

For \(S\) as in Theorem~\ref{main} put \(L_S(y)=\sum_{n\in S}(y^n-1)^{-1}\)
for \(|y|>1\). In particular, \(L_S(2)\) is irrational by
Theorem~\ref{period} with \(P_n(z)=z\) and \(q=1\).
For the set of all primes this is the theorem of Tao and Ter\"av\"ainen
\cite[Theorem~1.3]{tt}. Jha \cite[Theorem~1.1]{jha} treats arbitrary
bounded integer weights on prime powers at an integer base.
Our earlier criterion for periodic weights on primes
\cite[Theorems~1 and~3]{powers} covers several powers of an integer
base. Theorem~\ref{period} extends that criterion to the present
algebraic bases and pairwise coprime indices.

\begin{corollary}\label{powers}
For \(\alpha,K\) as in Theorem~\ref{period}, the numbers
\(1,L_S(\alpha),L_S(\alpha^2),L_S(\alpha^3),\ldots\)
are linearly independent over \(K\).
\end{corollary}
\begin{proof}
For a finite nonempty set of powers \(d\) take \(q\) to be their
least common multiple. A combination with coefficients \(\lambda_d\)
uses at each index the same polynomial
\[
 P(z)=\sum_d\lambda_d\sum_{i=1}^{q/d}z^{di},
\]
since dividing the inner sum by \(1-z^q\) gives \(z^d/(1-z^d)\).
For the least \(d\) with \(\lambda_d\ne0\) the coefficient of \(z^d\)
is exactly \(\lambda_d\). Apply Theorem~\ref{period}.
\end{proof}

\section{How to recover prescribed counts}\label{recovery}

We now prove Theorem~\ref{period}. A finite sum in \eqref{criterion}
belongs to \(K\). Suppose, towards a contradiction, that the sum
belongs to \(K\) and infinitely many \(P_n\) are nonzero. We may
remove \(1\) and every index sharing a prime factor with \(q\).
There are only finitely many such indices by pairwise coprimality.

\subsection{From a cofactor to an exponent}

Let \(x\) denote the sum after these removals. Multiply \(x\) and
the polynomials by one positive integer so that \(x\) and all
polynomial coefficients lie in \(\Z[\alpha]\). This is possible
since there are only finitely many coefficients and
\(1,\alpha,\ldots,\alpha^{[K:\Q]-1}\) form a basis of \(K\) over \(\Q\).

Write \(P_n(z)=\sum_{i=1}^q c_{n,i}z^i\), extending \(i\mapsto c_{n,i}\)
periodically. When \(n\mid k\), expansion of the denominator gives
the contribution \(c_{n,k/n}\) at exponent \(k\).
For example, if \(q=4\) and \(n\equiv3\bmod4\), then
\(k/n\equiv3k\bmod4\). In general \(n\) is invertible modulo \(q\),
so there is a unique \(q\)-periodic function \(w_n\) satisfying
\(w_n(ni)=c_{n,i}\). We have
\begin{equation}\label{coeff}
 x=\sum_{k\ge1}a(k)\alpha^{-k},\qquad
 a(k)=\sum_{\substack{n\in S\\ n\mid k}}w_n(k).
\end{equation}
Each \(w_n\) is determined by \(P_n\) and \(n\bmod q\), so the
set \(\W\) of these functions is finite. Since \(w_n\) vanishes
identically exactly when \(P_n=0\), some nonzero \(w\in\W\)
occurs for infinitely many indices.
Fix such a function and one \(r\in\{1,\ldots,q\}\) with \(w(r)\ne0\).

At each embedding \(\sigma:K\to\mathbb C\),
\begin{equation}\label{log}
 |\sigma a(k)|\ll \log(2k).
\end{equation}
Indeed each contributing index supplies a distinct prime divisor of \(k\),
and the weights are bounded at every embedding. This also justifies
the rearrangement in \eqref{coeff}. Constants in the rest of the proof
may depend on the fixed base, \(x\), period and list of weights.

\subsection{What two remainders tell us}

For \(m\ge1\) set
\[
 T_m=\alpha^m x-\sum_{k=1}^m a(k)\alpha^{m-k}\in\Z[\alpha].
\]
Knowing the remainders at the two ends of a block gives the exact value
\begin{equation}\label{block}
 \alpha^\ell T_m-T_{m+\ell}
   =\sum_{j=1}^{\ell}\alpha^{\ell-j}a(m+j).
\end{equation}
We will keep these remainders small at every embedding. This limits
how many different block values we can see, since \(T_m\) then has
bounded integer coordinates in the power basis.

Here is how two blocks can reveal two counts. Take \(q=4\) and
\(w(1)=1,\ w(3)=-1\). Use a block of length \(100\) after \(N\)
and one of length \(33\) after \(N/3\), with \(12\mid N\).
Suppose we arrange for \(t_1\) indices with weight \(w\) to divide
\(N+25\), and \(t_3\) others to divide \(N+15\). Take these indices
larger than \(100\) and coprime to \(3\). Each appears only once in
the first block. In the second block only the latter group appears,
since \(3\mid15\) and \(3\nmid25\).

After we subtract the contributions of all other indices,
the two right sides of \eqref{block} are
\[
 \begin{array}{c|l}
 \text{start}&\text{remaining value}\\ \hline
 N     & \alpha^{75}t_1-\alpha^{85}t_3\\
 N/3   & \alpha^{28}t_3 .
 \end{array}
\]
The sign changes because the offset \(15\) becomes \(5\), and both
starts are multiples of four. We can recover \(t_3\) first, then
\(t_1\). We never have to read off individual coefficients from a
sum of powers of \(\alpha\).

Why can a large count in the middle of a block leave both remainders
small? At the given value of \(\alpha\) the remainder is a forward tail.
At a conjugate of modulus less than one the defining finite sum
gives geometrically decreasing weights as we go backwards from \(m\).
\begin{align}
 T_m&=\sum_{j\ge1}a(m+j)\alpha^{-j},\label{forward}\\
 \sigma T_m&=(\sigma\alpha)^m\sigma x-
   \sum_{j=0}^{m-1}\sigma(a(m-j))(\sigma\alpha)^j
       && (|\sigma\alpha|<1).\label{backward}
\end{align}
If \(\alpha\) is nonreal, the embedding sending it to \(\bar\alpha\)
takes \(T_m\) to its complex conjugate. Thus \eqref{forward} already
bounds its modulus there. As in \cite[\S3]{dst}, we need control
at all embeddings. Here we use it to count possible values of \(T_m\).

\subsection{A position for each divisor}

Take a large integer \(D\) and put \(H=D^2\).
We will choose \(N\) divisible by all positive integers up to \(D\).
For selected divisors \(d\le D\) we use the block
\[
 N/d+j,\qquad 1\le j\le\ell_d=\lfloor H/d\rfloor.
\]
We need an offset \(h_d=dj_d\) with \(j_d\equiv r\bmod q\)
so that the weight at \(j_d\) is nonzero. It should stay well inside
the block to have little effect on the two remainders. We also want
to control which other blocks see this offset.

Multiplying \(r\) repeatedly by \(b=q+1\) preserves its residue
modulo \(q\) and introduces only prime factors of \(b\). We can therefore
use positions of the form \(rb^i\) and keep them coprime to all
our block divisors by excluding only those \(d\) that share a
prime factor with \(rb\). Put
\[
 \D=\{1\le d\le D:\gcd(d,rb)=1\},\qquad
 j_d=\max\{rb^i:i\ge0,\ rb^i\le H/(2d)\},\qquad h_d=dj_d .
\]
Here \(i\) runs over integers. For large \(D\), \(H/(2d)\ge D/2\ge r\).
Maximality and coprimality give
\begin{equation}\label{offset}
 \frac{H}{2b}<h_d\le\frac H2,\qquad
 d\mid h_e\quad\Longleftrightarrow\quad d\mid e
 \qquad(d,e\in\D).
\end{equation}
Indeed \(d\) is coprime to \(j_e\). In particular, equal offsets
would give mutual divisibility, so all the offsets are distinct.
Even restricting to \(d\equiv1\bmod rb\) shows that
\(\sum_{d\in\D}1/d\gg\log D\).

\subsection{Prescribing divisors by congruences}\label{crt}

We will arrange for \(t_e\) indices with function \(w\) to divide
\(N+h_e\). The farther \(h_e\) lies from the ends of the block,
the larger we can allow \(t_e\) to be. To quantify this, let
\[
 \rho=\max\bigl(\{|\alpha|^{-1}\}\cup
       \{|\sigma\alpha|:|\sigma\alpha|<1\}\bigr)<1,\qquad
 \eta=-\log\rho .
\]
At distance \(j\) from an endpoint the factor in the relevant
remainder will be at most \(\rho^j\). We prescribe a vector of integers
\begin{equation}\label{choices}
   0\le t_e\le M_e=\left\lfloor\exp\left(\frac{\eta H}{8be}\right)\right\rfloor,
   \qquad e\in\D .
\end{equation}
The exponent is a quarter of the decay exponent at distance \(H/(2be)\).

Here is the gain from overlapping the blocks. Choosing \(t_e\) gives us
\(\log_2(M_e+1)\) bits, of order \(H/e\). Since
\(\sum_{e\in\D}1/e\gg\log D\), we can prescribe on the order of
\(H\log D\) bits in all. Yet the blocks share just \(H\) positions
at which we must record unwanted divisors. We will show in
Section~\ref{counting} that their counts take only \(O(H\log\log H)\)
bits to record, and the two remainders per block cost only
\(O(D\log H)\) more. Since \(H=D^2\), both costs are \(o(H\log D)\).

A divisor we prescribe in the middle could reappear just
outside the block, where it would have a large effect on a remainder.
We therefore control divisibility up to \(H\) places on either
side of every endpoint. Multiplying the positions by \(d\) brings all
those offsets into the single interval
\[
 I=[-DH,H+DH]\cap\Z,\qquad B=|I|.
\]
Let \(\B\) consist of every member of \(S\) having a prime factor
at most \(B\). At most \(B\) members qualify. An index with a small
factor can itself be arbitrarily large. Include the \emph{whole}
index in the modulus
\[
 Q=q\,\operatorname{lcm}(1,\ldots,D)\prod_{n\in\B}n .
\]
Thus \(N\equiv0\bmod Q\) makes every \(N/d\) a multiple of \(q\)
and of every \(n\in\B\), even if \(d\) shares a factor with \(n\).

For each \(e\in\D\), mark a group of \(M_e\) indices outside \(\B\)
with function \(w\). Choose the groups disjointly and fix them for
all vectors. Write \(\R\) for the remaining unmarked indices outside
\(\B\). All indices outside \(\B\) are coprime to \(Q\).
For each vector impose \(N\equiv0\bmod Q\) and, in group \(e\), impose
\[
 \begin{array}{ll}
 N\equiv-h_e\pmod n & \text{for the first }t_e\text{ marked indices }n,\\
 N\equiv-(\max I+1)\pmod n & \text{for the rest of that group}.
 \end{array}
\]
By the Chinese remainder theorem we have a progression modulo
\(W=Q\prod_{n\ {\rm marked}}n\). Each mark exceeds \(B\), so within
\(I\) it divides \(N+h\) only at its prescribed offset, if that offset
is in \(I\). The size of \(W\) is unrestricted. Every member of
\(\R\) is coprime to \(W\).

\subsection{One record for all the blocks}\label{triangular}

For \(1\le h\le H\) record the counts
\[
 R_{h,u}=\#\{n\in\R:n\mid N+h,\ w_n=u\}
 \qquad (u\in\W).
\]
In the block after \(N/d\) all weights are evaluated at \(j\bmod q\).
For \(n\in\B\) the divisibility test is \(n\mid j\).
For every other \(n\) the test is \(n\mid N+dj\), since \(\gcd(n,d)=1\).
Consequently
\begin{equation}\label{split}
 a(N/d+j)=
 \sum_{\substack{n\in\B\\ n\mid j}}w_n(j)
 +\sum_{u\in\W}u(j)R_{dj,u}
 +\sum_{\substack{e\in\D\\h_e=dj}}w(j)t_e .
\end{equation}
The first term is fixed before the vector is chosen. For the second,
\(dj\le H\), so the same array works for every \(d\).

From \(T_{N/d},T_{N/d+\ell_d}\) and this array we can now compute
\eqref{block} and subtract the first two contributions in
\eqref{split}. By \eqref{offset} the result is
\begin{equation}\label{recover}
 \sum_{\substack{e\in\D\\ d\mid e}}
      \alpha^{\ell_d-h_e/d}w(h_e/d)t_e .
\end{equation}
In decreasing order of \(d\), every term with \(e>d\) is already
known. The multiplier of \(t_d\) is
\(\alpha^{\ell_d-j_d}w(r)\ne0\). Thus the array and the ordered
remainders determine the entire vector, even if we are never told
which \(N\) produced them.

\section{How few records suffice}\label{counting}

For each vector we need just one \(N\) in its progression with
a small record. A single estimate for prime divisors outside \(W\)
will bound both the total in the array and the size of the remainders.

\subsection{A common sample}

Write \(\omega_W(y)=\#\{p\text{ prime}:p\mid y,\ p\nmid W\}\) for
\(y\ge1\). As the progression grows longer the mean of this count
can grow too. We choose a subset on which it stays small at many
shifts, with \(k\) measuring distance from a block endpoint.

\begin{lemma}\label{sample}
Fix a residue class modulo \(W\), integer affine functions
\(g_1,\ldots,g_s\) with \(s\ge1\), and a constant \(A>0\).
Put \(J=\lceil A\log\log X\rceil\).
For all sufficiently large \(X\) there is a nonempty subset of the
class in \((X,2X]\) on which a uniformly chosen \(N\) satisfies
\begin{equation}\label{mean}
 \E\,\omega_W(N+g_i(k))\ll k+\log(2s)
 \quad (1\le i\le s,\ 1\le k\le J).
\end{equation}
The implied constant is absolute. The threshold for \(X\) may
depend on all the fixed data.
\end{lemma}

This is the first moment form of our earlier estimate for prime pairs
\cite[\S6, Lemma~3]{pairs}. There the depth was \(10\log\log X\).
Here \(\rho\) can be arbitrarily close to one, so we allow any fixed
multiple. We give the proof in Appendix~\ref{sieve}.

Fix \(D\), the groups of marks and a vector, hence also its progression.
Choose \(A>2/\eta\). In Lemma~\ref{sample} use \(s=H+4|\D|\) functions,
one for each position and two for each endpoint.
\[
 \begin{array}{ll}
 g(k)=h & (1\le h\le H),\\
 g(k)=dE+dk,\ \ g(k)=dE-d(k-1) & (d\in\D,\ E\in\{0,\ell_d\}).
 \end{array}
\]
Indeed, for \(m=N/d+E\), multiplying \(m+k\) or \(m-(k-1)\)
by \(d\) gives \(N+g(k)\) for the corresponding function.
Starting at \(k=1\) includes the coefficient at \(m\) in
\eqref{backward}.
Take \(X\) so large that \(H<J<m\le3X\) at every endpoint.
There is no upper limit on \(X\).

Each member of \(\R\) dividing \(N+h\) supplies a prime divisor
outside \(W\), distinct from those supplied by all the others.
Using the constant functions at \(k=1\) gives
\begin{equation}\label{interior}
 \E\sum_{h,u}R_{h,u}\le\sum_{h=1}^H\E\,\omega_W(N+h)
 \ll H\log(2H).
\end{equation}
Prime counts suffice for this estimate. In \eqref{split} we still
record the numbers of \emph{whole indices} dividing \(N+h\).

\subsection{The two directions at an endpoint}

Recall the forward tail \eqref{forward} and the finite backward
sum \eqref{backward} for the two kinds of embeddings.
The initial term in \eqref{backward} is bounded. The coefficients in
both sums carry factors of modulus at most \(\rho^j\).
Keep the first \(J\) terms of each sum, beginning at \(j=1\) forwards
and at \(j=0\) backwards. The omitted terms together contribute
\[
 \ll\sum_{j\ge J}\rho^j\bigl(\log(6X)+j+1\bigr)
 \ll \rho^J\bigl(\log(6X)+J+1\bigr)=o(1)
\]
by \eqref{log} and the choice of \(A\). A fixed cutoff at \(H\)
would leave an uncontrolled factor of \(\log X\).

We bound the first \(J\) terms in three parts.
For \(\R\), each index dividing the position also divides that
position multiplied by \(d\). Apply \eqref{mean} to the two functions
for this endpoint, with \(k=j\) forwards and \(k=j+1\) backwards.
The expected absolute contribution is at most a constant times
\[
 \sum_{j\ge0}\rho^j(j+1+\log(2s))\ll 1+\log(2s).
\]
For \(\B\), summing the geometric weights costs \(O(B)\) by
\(|\B|\le B\).

For the marks, first take \(j\le H\). Then \(d(E\pm j)\in I\),
so a hit by group \(e\) requires \(d(E\pm j)=h_e\).
By \eqref{offset} this forces \(d\mid e\). From the left endpoint
the distance is \(h_e/d>H/(2bd)\). From the right it is
\(\ell_d-h_e/d\ge H/(2d)-1\). In either case the cost of the
group at this one position is
\[
 \ll M_e\,\rho^{H/(2bd)-1}
 \le \exp\left(\eta+\frac{\eta H}{8be}-\frac{\eta H}{2bd}\right)
 \le \exp(\eta),
\]
since \(e\ge d\). There are at most \(D\) groups. For \(j>H\)
even counting every mark at every position costs only
\(O(D\exp(\eta H/(8b))\rho^H)=O(1)\).

\subsection{Counting the possibilities}

Summing the bounds over the \(2|\D|\) endpoints and the fixed number
of embeddings gives \(\E\sum_{m,\sigma}|\sigma T_m|\ll D(1+B+D+\log(2s))\).
By Markov's inequality each of this sum and the count in
\eqref{interior} exceeds four times its mean with probability at most
\(1/4\). Thus we can bound both at the same \(N\). Since \(B=O(DH)\)
and \(D^2=H\), we obtain
\begin{equation}\label{record}
 \sum_{h,u}R_{h,u}\ll H\log(2H),\qquad
 \max_{m,\sigma}|\sigma T_m|\ll H^2 .
\end{equation}
The bounds are independent of the size of \(W\). This is what
allows the indices in the marked groups to grow arbitrarily fast.

There are \(a=H|\W|\) nonnegative integer entries in the array.
If their sum is at most \(L=\lfloor C H\log(2H)\rfloor\), then
by adding one entry for the unused allowance we get at most
\[
 \binom{L+a}{a}\le \left(\frac{\mathrm e(L+a)}a\right)^a
 =\exp\bigl(O(H\log\log(3H))\bigr)
\]
possibilities. Each remainder has only \(H^{O(1)}\) possibilities.
Indeed, the vector of its images at the embeddings is obtained from
its integer coordinates in the power basis by the fixed Vandermonde
matrix on the distinct conjugates of \(\alpha\). Applying the inverse
to \eqref{record} bounds every coordinate by \(O(H^2)\).
Thus the logarithm of the number of possible records is at most
\[
 O\bigl(H\log\log(3H)+D\log H\bigr)=o(H\log D).
\]
On the other hand, the logarithm of the number of vectors in
\eqref{choices} is at least
\[
 \sum_{e\in\D}\log(M_e+1)
 \ \ge\ \frac{\eta H}{8b}\sum_{e\in\D}\frac1e
 \ \gg\ H\log D .
\]
Every vector admits a record by \eqref{record}. No two vectors can
share one by \eqref{recover}. This contradiction for large \(D\)
proves Theorem~\ref{period}. \hfill\(\square\)

\appendix
\section{A sample for many shifts}\label{sieve}

\begin{proof}[Proof of Lemma~\ref{sample}]
We use the block sieve of Hooley \cite[(6)--(8)]{hooley} in the
form of Ford and Halberstam \cite[Lemma~1]{ford}, with the
depth-dependent exclusions from \cite[\S6]{pairs}.
A large prime can exclude divisibility at many positions. A small
prime might have all its residues used up even at the first position
of each of the \(s\) rows. We limit the exclusions to half the
residues at each prime. We can also afford to leave more prime
factors at greater depths since the right side of \eqref{mean}
grows with \(k\).

\paragraph{Which divisors to exclude.}
Put \(z_j=X^{2^{-j}}\) for \(j\ge0\) and let \(j_1\) be the last
index with \(z_j\ge2\). Each block \(z_{j+1}<p\le z_j\) has
\(\sum 1/p\le4\). Indeed
\(\sum_{p\le z}\lfloor z/p\rfloor\log p\le\log(\lfloor z\rfloor!)\le z\log z\),
and for \(\sqrt z<p\le z\) we have
\(\lfloor z/p\rfloor\ge z/(2p)\) and \(\log p>(\log z)/2\).

Use blocks \(j_0\le j\le j_1\), where
\(j_0=\lceil C_0\log(2s)\rceil\) for a sufficiently large absolute
\(C_0\). For each prime \(p\nmid W\) in block \(j\) forbid
\[
 N\equiv-g_i(t)\pmod p,\qquad
 1\le i\le s,\quad 1\le t\le \min(j,\lfloor p/(2s)\rfloor).
\]
There are \(\nu_p\le\min(sj,p/2)\) distinct forbidden residues.
Our sample consists of the integers in the given progression in
\((X,2X]\) avoiding all these residues.

\paragraph{Counting survivors.}
First choose residues independently and uniformly at the block
primes outside \(W\). In block \(j\) the number \(Y_j\) of primes
giving a forbidden hit has mean \(\mu_j=\sum_p\nu_p/p\le4sj\).
The probability of no hit is
\(v_j=\prod_p(1-\nu_p/p)\ge\exp(-2\mu_j)\).
Thus
\[
 v=\prod_j v_j\ge\exp(-O(s(j_1+1)^2))=X^{-o(1)}
\]
since \(s\) is fixed and \(j_1=O(\log\log X)\).

To transfer this estimate to an interval we need short
inclusion-exclusion sums. In block \(j\) use the even truncation
\(a_j=200s(j+1)\) and put
\[
 U_j=\sum_{t=0}^{a_j}(-1)^t\binom{Y_j}t,\qquad
 B_j=\binom{Y_j}{a_j}.
\]
The Bonferroni inequalities give
\(U_j-B_j\le\mathbf1_{\{Y_j=0\}}\le U_j\).
In the independent model,
\[
 \E B_j\le\frac{\mu_j^{a_j}}{a_j!}
 \le(\mathrm e\mu_j/a_j)^{a_j}\le 2^{-j-6}v_j ,
\]
by \(\mathrm e\mu_j/a_j\le\mathrm e/50\) and \(v_j\ge e^{-8sj}\).
Replacing one block indicator at a time by its nonnegative upper
bound shows that the full survival indicator lies between
\[
 \prod_j U_j-\sum_j B_j\prod_{i\ne j}U_i
 \qquad\text{and}\qquad \prod_j U_j .
\]
By independence of the blocks the upper mean is at most \(v\prod_j(1+2^{-j-6})\le 2v\).
The loss in the lower bound is at most \(2v\sum_{j\ge1}2^{-j-6}\),
so the lower mean is at least \(0.9v\).

\paragraph{Transfer to the progression.}
Each term after expansion specifies a residue at each of several
distinct primes with product \(P\) coprime to \(W\). The probability
of that specification on the progression before sieving is
\(1/P+O(W/X)\) by the Chinese remainder theorem. In block \(j\)
we choose at most \(a_j\) primes, each with at most \(sj\) residues.
Choose \(C_0\) so that \(\sum_{j\ge j_0}a_j2^{-j}<1/8\). Counting
terms with multiplicity in either bound gives at most
\[
 (j_1+2)\prod_{j=j_0}^{j_1}(1+sjz_j)^{a_j}
 \le X^{1/8+o(1)} .
\]
In fact the factors \(z_j^{a_j}\) cost at most \(X^{1/8}\)
and the logarithm of the remaining product is
\(O_s((j_1+1)^2\log(j_1+2))\). The total error is at most
\(X^{-3/4}\) for sufficiently large \(X\) with \(W,s\) fixed.
The survival probability is therefore at least \(v/2\).

For any prime \(p\nmid W\), omit the exclusions at \(p\) in the
upper bound and require one residue modulo \(p\). The model
survival product increases by at most a factor of two, and the
specified residue costs \(1/p\). The transfer error is unchanged
in order, since the extra prime and residue are fixed in each term.
Dividing by the lower bound for survival gives, uniformly in \(p,c\),
\[
 \Pr_{\rm sample}(N\equiv c\bmod p)\ll 1/p+X^{-1/2}.
\]

\paragraph{Recovering the mean.}
At depth \(k\), no prime outside \(W\) between \(2sk\) and
\(z_{\max(j_0,k)}\), inclusive, can divide \(N+g_i(k)\). For the
remaining candidates up to \(X^{1/4}\), the sum of \(1/p\) is
\(O(k+\log(2s))\). Below \(2sk\) use the harmonic sum, and above
\(z_{\max(j_0,k)}\) use at most \(\max(j_0,k)\) blocks of mass at
most four each. This also works when the latter cutoff is below two.
Summing the \(X^{-1/2}\) terms costs \(O(X^{-1/4})\).
Finally \(1\le N+g_i(k)\le3X\) for all the required \(k\) once
\(X\) is large, since the functions are fixed and affine.
Five prime divisors above \(X^{1/4}\) would have product
greater than \(3X\) for large \(X\). This proves \eqref{mean}.
\end{proof}

\section*{Verification}

All three programs are in the \texttt{checks/} directory of the
accompanying verification archive. They illustrate finite steps
of the proof. The program \texttt{check\_expansions.py} tests
\eqref{binet} in \(\Z[\ph]\) and the permutations in
Corollary~\ref{four}. The program \texttt{check\_recovery.py}
checks \eqref{offset} and recovers prescribed counts from blocks
with composite indices using \eqref{split}--\eqref{recover}.
The program \texttt{check\_sieve.py} compares the two block
bounds in Appendix~\ref{sieve} with exact finite counts.

On 11 December 2026 an independent AI audit of the first draft
reviewed the mathematics and exposition and found no gap. It reproduced
the finite checks and tested recovery for 783 vectors at each
of the bases \(-2\), \(\ph\) and \(1+i\).


\begin{thebibliography}{9}
\bibitem{dst}
D.~Duverney, Y.~Suzuki and Y.~Tachiya, Linear independence results
for sums of reciprocals of Fibonacci and Lucas numbers,
\emph{Acta Math.\ Hungar.} \textbf{162} (2020), 375--392.
\href{https://doi.org/10.1007/s10474-020-01060-3}{Journal}.
Numbering follows \href{https://arxiv.org/abs/1908.07290v1}{arXiv:1908.07290v1}.

\bibitem{erdos}
P.~Erd\H{o}s, On the irrationality of certain series,
\emph{Math.\ Student} \textbf{36} (1968), 222--226 (issued 1969).
\href{https://users.renyi.hu/~p_erdos/1969-09.pdf}{Author's archive}.

\bibitem{ford}
K.~Ford and H.~Halberstam, The Brun--Hooley sieve,
\emph{J.\ Number Theory} \textbf{81} (2000), 335--350.
\href{https://doi.org/10.1006/jnth.1999.2479}{Journal}.
\href{https://ford126.web.illinois.edu/wwwpapers/hooleysieve.pdf}{Authors' manuscript}.

\bibitem{hooley}
C.~Hooley, On an almost pure sieve,
\emph{Acta Arith.} \textbf{66} (1994), 359--368.
\href{https://doi.org/10.4064/aa-66-4-359-368}{Journal}.

\bibitem{jha}
S.~K.~Jha, \emph{Rationality and periodicity for additive arithmetic
functions}, 2026.
\href{https://github.com/ramanujamath/additive-functions-rationality-periodicity/blob/main/paper/main.pdf}{Author's manuscript}.

\bibitem{ringer}
S.~Ringer, \emph{The Erd\H{o}s--Borwein constant and the digits
of Lambert series}.
\href{https://hexagonmath.org/2612.01141v1}{Hexagon 2612.01141v1}.

\bibitem{tt}
T.~Tao and J.~Ter\"av\"ainen, \emph{Quantitative correlations and
some problems on prime factors of consecutive integers}.
\href{https://arxiv.org/abs/2512.01739v2}{arXiv:2512.01739v2}.

\bibitem{powers}
twinheterodox, \emph{Prime Lambert sums at powers of one base}.
\href{https://hexagonmath.org/2611.01468v1}{Hexagon 2611.01468v1}.

\bibitem{pairs}
twinheterodox, \emph{Every infinite selection of prime pairs gives
an irrational Lambert sum}.
\href{https://hexagonmath.org/2612.01288v1}{Hexagon 2612.01288v1}.
\end{thebibliography}
\end{document}